\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Numerical ranges of products of normal matrices: order three suffices}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\file}[1]{\texttt{#1}}

\title[Products of normal matrices]{Numerical ranges of products of normal matrices: order three suffices}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{47A12, 15A60, 47B15}
\keywords{numerical range, normal matrix, product of matrices}

\begin{document}

\begin{abstract}
Let $A_1$ and $A_2$ be normal matrices of order $n$, and let $z$ be a point of the numerical range
$W(A_1A_2)$ of their product. In 2024 Drury asked whether there are always normal matrices $B_1$ and $B_2$ of order
three with $W(B_j)\subseteq W(A_j)$ and $z\in W(B_1B_2)$. We show that the answer is yes, and that the same is true for
products of any number of normal matrices. For two factors the eigenvalues of $B_j$ can be chosen among those of
$A_j$, and in this case the answer can also be put together from theorems in Drury's paper. Order three cannot be
replaced by
order two: we give two normal matrices of order three with entries $0$ and $\pm1$ such that $-1/2\in W(A_1A_2)$, while
$-1/2\notin W(B_1B_2)$ for all normal matrices $B_j$ of order two with $W(B_j)\subseteq W(A_j)$. Order three also
suffices for
products of any number of arbitrary matrices, and for bounded normal operators on a Hilbert space, if the closure of
$W(A_j)$ takes the
place of $W(A_j)$.
\end{abstract}

\maketitle

\section{Introduction}

The numerical range of a complex matrix $A$ of order $n$ is the set
\[
  W(A)=\{x^*Ax:\ x\in\CC^n,\ |x|=1\}.
\]
It is compact and convex, and if $A$ is normal, it is the convex hull of the eigenvalues of $A$. Drury \cite{D2} asks what
can be said about $W(A_1A_2)$ if only $W(A_1)$ and $W(A_2)$ are known. The starting point is that matrices of order two
suffice
\cite[Lemma 1]{D2}: for every $z\in W(A_1A_2)$ there are $2\times2$ matrices $B_1,B_2$ with $W(B_j)\subseteq W(A_j)$ and
$z\in W(B_1B_2)$. They are compressions of $A_1$ and $A_2$ to a space of dimension two. If $A_1$ and $A_2$ are normal,
these
compressions are in general not normal, and Drury's paper ends with a question about this case. In our words it reads as
follows.

\begin{question}[Drury {\cite[Question 1, p.~320]{D2}}]\label{q:drury}
Let $A_1$ and $A_2$ be normal complex matrices of order $n$, and let $z\in W(A_1A_2)$. Are there always normal matrices
$B_1$ and
$B_2$ of order $3$ such that $W(B_1)\subseteq W(A_1)$, $W(B_2)\subseteq W(A_2)$ and $z\in W(B_1B_2)$?
\end{question}

The answer is yes, for two factors and for more.

\begin{theorem}\label{thm:main}
Let $k\ge2$, let $A_1,\dots,A_k$ be complex matrices of order $n$, and let $z\in W(A_1A_2\cdots A_k)$. Then there are
matrices
$B_1,\dots,B_k$ of order $3$ such that $W(B_j)\subseteq W(A_j)$ for all $j$ and $z\in W(B_1B_2\cdots B_k)$, and such
that $B_j$ is
normal whenever $A_j$ is normal. If $k=2$ and $A_1$ and $A_2$ are normal, then normal matrices $B_1$ and $B_2$ can be
chosen such
that every eigenvalue of $B_j$ is an eigenvalue of $A_j$.
\end{theorem}

For normal matrices order three is best possible, as the following example shows.

\begin{theorem}\label{thm:example}
The matrices
\[
  A_1=\begin{pmatrix}1&-1&0\\0&1&-1\\-1&0&1\end{pmatrix},\qquad
  A_2=\begin{pmatrix}1&-1&0\\0&1&1\\1&0&1\end{pmatrix}
\]
are normal, both have the eigenvalues $0$ and $(3\pm i\sqrt3)/2$, and $-\frac12\in W(A_1A_2)$. If $B_1$ and $B_2$ are
normal matrices
of the same order with $W(B_j)\subseteq W(A_j)$ and $-\frac12\in W(B_1B_2)$, then all three numbers $0$ and
$(3\pm i\sqrt3)/2$ are eigenvalues of $B_1$ and of $B_2$. In particular, $B_1$ and $B_2$ have order at least $3$.
\end{theorem}

If we add factors $A_3=\dots=A_k=I$, for which only $B_j=I$ is possible, we get the same for $k$ normal factors. For
matrices that
are not normal, order two suffices for $k=2$ by Drury's lemma, but not for $k\ge3$ (Proposition~\ref{prop:three}).

\subsection*{What was known}

For given numbers $a_1,\dots,a_n$ and $b_1,\dots,b_n$ Drury described all points of $W(A_1A_2)$, where $A_1$ and $A_2$
run through
the normal matrices with these eigenvalues \cite[Theorems 3 and 4]{D1}, \cite[Theorem 2]{D2}. They are the numbers $z$
for which
there are nonnegative weights $s_i$ and $t_i$, both with sum $1$, such that
\begin{equation}\label{eq:criterion}
  \Bigl|z-\sum_is_ia_i\cdot\sum_it_ib_i\Bigr|\le
  \Bigl(\sum_is_i\Bigl|a_i-\sum_ls_la_l\Bigr|^2\Bigr)^{1/2}\Bigl(\sum_it_i\Bigl|b_i-\sum_lt_lb_l\Bigr|^2\Bigr)^{1/2}.
\end{equation}
So for two normal factors everything depends on how large the standard deviation of the eigenvalues can be if their
mean is given. By
\cite[Lemma 19]{D2} at most three eigenvalues are needed for the maximum if no four of them lie on a line or on a
circle, and
\cite[Theorem 21]{D2} expresses the maximum in the general case as a supremum over triangles whose vertices are extreme
points of
the numerical range. Together with Theorems 2, 8 and 18 of \cite{D2} this gives a positive answer to
Question~\ref{q:drury}, although the paper does not say so. The proof below is direct. It does not need general
position, because it
uses only that a linear function on a polytope takes its maximum at a vertex, and it works for any number of factors.
After the first version of this paper was public, Drury told us that he had already found the answer to his question himself.

The point $-\frac12$ of Theorem~\ref{thm:example} lies on the boundary of the region that Drury found in \cite[Example
12]{D2} for
the same triangle $W(A_1)=W(A_2)$. That order two does not suffice is not stated in \cite{D2}.

For a single normal matrix a reduction to few eigenvalues is older. Davis \cite{Da} extended the inequality of Kantorovich
to normal matrices $A$ with positive definite real part and showed that the least value of
$\operatorname{Re}(x^*Ax)/(|x|\,|Ax|)$ can be found from the pairs of eigenvalues of $A$ (quoted from the review in zbMATH).

\section{Order three suffices}\label{sec:proof}

\begin{lemma}\label{lem:three}
Let $a_1,\dots,a_n\in\CC$, and let $s_1,\dots,s_n\ge0$ with $\sum_is_i=1$. Put $m=\sum_is_ia_i$. Then there are
$p_1,\dots,p_n\ge0$, at
most three of them different from $0$, such that
\[
  \sum_ip_i=1,\qquad\sum_ip_ia_i=m,\qquad\sum_ip_i|a_i|^2\ge\sum_is_i|a_i|^2 .
\]
\end{lemma}

\begin{proof}
The set $\mathcal P$ of all $p\in\RR^n$ with $p_i\ge0$, $\sum_ip_i=1$ and $\sum_ip_ia_i=m$ is a polytope, and it
contains $s$. The
linear function $\sum_ip_i|a_i|^2$ takes its maximum on $\mathcal P$ at a vertex $p$. Suppose that four coordinates of
$p$ are
different from $0$. The conditions $\sum_ih_i=0$ and $\sum_ih_ia_i=0$ are three real linear equations. So they have a
solution
$h\in\RR^n$, $h\ne0$, whose coordinates are $0$ except for these four. For small $\delta>0$ both $p+\delta h$ and
$p-\delta h$ belong
to $\mathcal P$, and $p$ is not a vertex, a contradiction.
\end{proof}

\begin{lemma}\label{lem:factor}
Let $A$ be a matrix of order $n$, let $y\in\CC^n$ be a unit vector, and write $Ay=my+r$ with $r$ orthogonal to $y$. Let
$y'\in\CC^3$
be a unit vector.
\begin{enumerate}
\item[(a)] If $A$ is normal, there are a number $S\ge|r|$ and three eigenvalues of $A$ (some of them may be equal) with
the following
property. For every $r'\in\CC^3$ that is orthogonal to $y'$ and has length $S$, there is a normal matrix $B$ of order
$3$ with these
eigenvalues and with $By'=my'+r'$.
\item[(b)] For every $r'\in\CC^3$ that is orthogonal to $y'$ and has length $|r|$, there is a matrix $B$ of order $3$ with
$W(B)\subseteq W(A)$ and $By'=my'+r'$. If $A$ is normal, then $B$ can be chosen normal.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a_1,\dots,a_n$ be the eigenvalues of $A$ for an orthonormal basis $e_1,\dots,e_n$ of eigenvectors, and let
$s_i=|e_i^*y|^2$.
Then $\sum_is_i=1$, $m=y^*Ay=\sum_is_ia_i$ and $|r|^2=|Ay|^2-|m|^2=\sum_is_i|a_i|^2-|m|^2$. By Lemma~\ref{lem:three}
there are three
eigenvalues $c_1,c_2,c_3$ (if fewer are needed, we repeat one of them with weight $0$) and weights $p_1,p_2,p_3\ge0$
with sum $1$ such
that $\sum_ip_ic_i=m$ and
\[
  S^2:=\sum_ip_i|c_i-m|^2=\sum_ip_i|c_i|^2-|m|^2\ge|r|^2 .
\]
Let $D=\diag(c_1,c_2,c_3)$, $v=(\sqrt{p_1},\sqrt{p_2},\sqrt{p_3})^T$ and $t=Dv-mv$. Then $|v|=1$, $v^*Dv=m$, so
$v^*t=0$, and
$|t|^2=\sum_ip_i|c_i-m|^2=S^2$. Now let $r'$ be orthogonal to $y'$ with $|r'|=S$. There is a unitary matrix $V$ with
$Vy'=v$ and
$Vr'=t$. The matrix $B=V^*DV$ is normal with the eigenvalues $c_1,c_2,c_3$, and $By'=V^*Dv=V^*(mv+t)=my'+r'$.

(b) If $A$ is normal, we replace the numbers $c_i$ in the proof of (a) by $m+\frac{|r|}S(c_i-m)$ (by $m$ if $S=0$).
They belong to
$W(A)$, because this set is convex and contains $m$ and all $c_i$. With the same weights they have the mean $m$, and
the sum of the
$p_i|c_i-m|^2$ is now $|r|^2$. The rest of the proof does not change, and $W(B)$ is the convex hull of the three new
numbers.

If $A$ is not normal, then $n\ge2$. Let $C$ be the compression of $A$ to a space of dimension two that contains $y$ and
$r$, and let
$C'$ be the direct sum of $C$ and the number $m$, a matrix of order three. Then $W(C')$ is the convex hull of $W(C)$
and $m$, and so
it is a part of $W(A)$. As vectors in the space of dimension two, $y$ and $r$ satisfy $Cy=my+r$. A unitary matrix that
maps $y$ to $y'$
and $r$ to $r'$ transforms $C'$ into $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $z=x^*A_1A_2\cdots A_kx$ with $|x|=1$. Put
\[
  p=A_1^*x,\qquad y_k=x,\qquad y_{j-1}=A_jy_j\quad(j=k,k-1,\dots,2),
\]
so that $z=p^*y_1$. Let $y_k'\in\CC^3$ be any unit vector. We construct $B_1$ and then $B_k,B_{k-1},\dots,B_2$ such
that the vectors
$p'=B_1^*y'_k$ and $y'_{j-1}=B_jy_j'$ satisfy
\begin{equation}\label{eq:same}
  |p'|=|p|,\qquad|y_j'|=|y_j|,\qquad(p')^*y_j'=p^*y_j\qquad(j=k,k-1,\dots,1).
\end{equation}
For $j=1$ this gives $(y_k')^*B_1B_2\cdots B_ky_k'=(p')^*y_1'=p^*y_1=z$, as claimed.

Write $p=\overline mx+u$ with $u$ orthogonal to $x$, and choose any $u'\in\CC^3$ orthogonal to $y_k'$ with $|u'|=|u|$. By
Lemma~\ref{lem:factor}(b) for the matrix $A_1^*$ there is a matrix $B_1$ with $W(B_1)\subseteq W(A_1)$ and
$B_1^*y_k'=\overline my_k'+u'=p'$. So \eqref{eq:same} is true for $j=k$.

Let \eqref{eq:same} be true for some $j\ge2$. If $y_j=0$, then $y_{j-1}=0$, and we can take $B_j=bI$ with any $b\in
W(A_j)$. Otherwise
let $y=y_j/|y_j|$ and $y'=y_j'/|y_j|$, and write $A_jy=my+r$ with $r$ orthogonal to $y$. Let $q$ and $q'$ be the
components of $p$ and
$p'$ that are orthogonal to $y$ and to $y'$. Since $|p'|=|p|$ and $(p')^*y'=p^*y$, we have $|q'|=|q|$. Hence
$|p^*r|=|q^*r|\le|q'|\,|r|$. The vectors in $\CC^3$ that are orthogonal to $y'$ form a space of dimension two, which
contains $q'$. So
there is a vector $r'$ in this space with
\[
  |r'|=|r|\qquad\text{and}\qquad(p')^*r'=(q')^*r'=p^*r .
\]
By Lemma~\ref{lem:factor}(b) there is a matrix $B_j$ with $W(B_j)\subseteq W(A_j)$ and $B_jy'=my'+r'$. Then
$y'_{j-1}=|y_j|(my'+r')$ and $y_{j-1}=|y_j|(my+r)$ have the same length, and the inner product of the first one with
$p'$ is that of the
second one with $p$. This is \eqref{eq:same} for $j-1$. If $A_j$ is normal, the lemma gives a normal matrix $B_j$, also
for $j=1$, and
so the first part of the theorem is proved.

Now let $k=2$, and let $A_1$ and $A_2$ be normal. Write $A_1^*x=\overline{m_1}x+u$ and $A_2x=m_2x+v$ with $u$ and $v$
orthogonal to
$x$. Then $z=(A_1^*x)^*(A_2x)=m_1m_2+u^*v$. Let $S_1\ge|u|$ and $S_2\ge|v|$ be the numbers from
Lemma~\ref{lem:factor}(a) for the normal
matrices $A_1^*$ and $A_2$. We have $|u^*v|\le S_1S_2$. So in the space of dimension two of all vectors in $\CC^3$
orthogonal to $y_2'$
there are vectors $r_1,r_2$ of lengths $S_1$ and $S_2$ with $r_1^*r_2=u^*v$. The lemma gives normal matrices $B_1$ and
$B_2$ whose
eigenvalues are eigenvalues of $A_1$ and $A_2$ such that $B_1^*y_2'=\overline{m_1}y_2'+r_1$ and $B_2y_2'=m_2y_2'+r_2$.
Then
$(y_2')^*B_1B_2y_2'=m_1m_2+r_1^*r_2=z$.
\end{proof}

\begin{remark}\label{rem:circle}
The three eigenvalues in Lemma~\ref{lem:three} can be read off from a picture. Suppose that a closed disc with center
$o$ and radius
$R$ contains all the numbers $a_i$, and that $m$ is a convex combination of numbers $a_i$ on its boundary circle. For
all weights $p$
with mean $m$ we have
\[
  \sum_ip_i|a_i|^2-|m|^2=\sum_ip_i|a_i-o|^2-|m-o|^2\le R^2-|m-o|^2,
\]
with equality if only the $a_i$ on the circle have weights different from $0$. So any three of them whose triangle
contains
$m$ will do. There is always such a disc: this is the dual of the linear program in the proof of Lemma~\ref{lem:three}.
\end{remark}

\section{Order two does not suffice}\label{sec:example}

\begin{proof}[Proof of Theorem~\ref{thm:example}]
Let $\Pi$ be the permutation matrix with $A_1=I-\Pi$, and let $E=\diag(1,1,-1)$. Then $A_2=EA_1E$. The eigenvalues of
the unitary
matrix $\Pi$ are the third roots of unity. So $A_1$ and $A_2$ are normal, and their eigenvalues are $0$ and
$1-\frac12(-1\pm i\sqrt3)=\frac12(3\mp i\sqrt3)$. Moreover
\[
  A_1A_2=\begin{pmatrix}1&-2&-1\\-1&1&0\\0&1&1\end{pmatrix},\qquad
  A_1A_2\begin{pmatrix}1\\1\\0\end{pmatrix}=\begin{pmatrix}-1\\0\\1\end{pmatrix},
\]
and with $x=(1,1,0)^T/\sqrt2$ we get $x^*A_1A_2x=-\frac12$.

Let $T=W(A_1)=W(A_2)$. This is the triangle with the vertices $0$ and $(3\pm i\sqrt3)/2$, which lie on the circle
$|w-1|=1$
(Figure~\ref{fig:triangles}). So we have $|w-1|\le1$ for all $w\in T$, with equality only at the three vertices.

Now let $B_1$ and $B_2$ be normal matrices of order $N$ with $W(B_j)\subseteq T$, and let $x\in\CC^N$ be a unit vector
with
$x^*B_1B_2x=-\frac12$. Put
\[
  f=B_2x-x,\qquad g=B_1^*x-x .
\]
All eigenvalues $w$ of $B_1$ and $B_2$ satisfy $|w-1|\le1$. So the normal matrices $B_2-I$ and $(B_1-I)^*$ have norm at
most $1$, and
$|f|\le1$, $|g|\le1$. Expanding the squares, we see that
\begin{equation}\label{eq:square}
  2\operatorname{Re}\,(x+g)^*(x+f)=|x+f+g|^2+1-|f|^2-|g|^2 .
\end{equation}
The left side is $2\operatorname{Re}\,(B_1^*x)^*(B_2x)=2\operatorname{Re}\,x^*B_1B_2x=-1$, and the right side is at
least $0+1-1-1=-1$. So
equality holds everywhere: $x+f+g=0$ and $|f|=|g|=1$. Hence
\[
  -\tfrac12=(x+g)^*(x+f)=(-f)^*(-g)=f^*g,
\]
and since $x=-f-g$, we get
\[
  x^*B_2x=x^*(x+f)=-x^*g=(f+g)^*g=\tfrac12,\qquad
  x^*B_1^*x=x^*(x+g)=-x^*f=(f+g)^*f=\tfrac12 .
\]

Let $\xi_i$ be the coordinates of $x$ in an orthonormal basis of eigenvectors of $B_2$, and let $w_i$ be the
eigenvalues. Then
$\sum_i|\xi_i|^2=1$ and $\sum_i|\xi_i|^2|w_i-1|^2=|f|^2=1$, and therefore $|w_i-1|=1$ for all $i$ with $\xi_i\ne0$.
These $w_i$ are
vertices of $T$, and $\frac12=x^*B_2x=\sum_i|\xi_i|^2w_i$ is a convex combination of them. But $\frac12$ is an interior
point of $T$,
and so it is not a convex combination of two vertices. Hence all three vertices are eigenvalues of $B_2$. The same
argument with $g$ in
place of $f$ shows this for $B_1^*$, whose numerical range is also a part of $T$, and thus for $B_1$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.9]
  \draw[gray] (1,0) circle (1);
  \draw[->,gray] (-0.45,0) -- (2.5,0);
  \draw[very thick] (0,0) -- (1.5,0.8660) -- (1.5,-0.8660) -- cycle;
  \draw[thick,dashed] (0,0) -- (1,1) -- (1,-1) -- cycle;
  \fill (0,0) circle (0.035);
  \fill (1.5,0.8660) circle (0.035);
  \fill (1.5,-0.8660) circle (0.035);
  \fill (1,1) circle (0.035);
  \fill (1,-1) circle (0.035);
  \fill (0.5,0) circle (0.035);
  \fill (1,0) circle (0.02);
  \node[above left] at (0,0) {$0$};
  \node[below] at (0.5,-0.02) {$\frac12$};
  \node[below right] at (1,0) {$1$};
  \node[right] at (1.53,0.93) {$\frac12(3+i\sqrt3)$};
  \node[right] at (1.53,-0.93) {$\frac12(3-i\sqrt3)$};
  \node[above] at (1,1.02) {$1+i$};
  \node[below] at (1,-1.02) {$1-i$};
  \begin{scope}[shift={(4.4,0)}]
    \draw[->,very thick] (0,0) -- (1,0);
    \draw[->,very thick] (0,0) -- (-0.5,0.8660);
    \draw[->,very thick] (0,0) -- (-0.5,-0.8660);
    \draw[->] (0,0) -- (0.5,0.8660);
    \draw[->] (0,0) -- (0.5,-0.8660);
    \node[right] at (1,0) {$x$};
    \node[left] at (-0.5,0.8660) {$f$};
    \node[left] at (-0.5,-0.8660) {$g$};
    \node[right] at (0.5,0.8660) {$B_2x=x+f$};
    \node[right] at (0.5,-0.8660) {$B_1^*x=x+g$};
  \end{scope}
\end{tikzpicture}
\caption{Left: the triangle $T$ of Theorem~\ref{thm:example} in the circle $|w-1|=1$. The point $\frac12$ is in the
interior. The dashed
triangle has the same properties and leads to other examples (Remark~\ref{rem:others}). Right: the case of equality in
the proof. The
three unit vectors $x,f,g$ have the sum $0$, and $(B_1^*x)^*(B_2x)=\cos120^\circ=-\frac12$.}
\label{fig:triangles}
\end{figure}

\begin{remark}\label{rem:others}
Let $T_1$ and $T_2$ be any two triangles whose vertices lie on the circle $|w-1|=1$ and which contain $\frac12$ in
their interior, for
example the two triangles in Figure~\ref{fig:triangles}. The proof shows in the same way: if $B_1,B_2$ are normal with
$W(B_j)\subseteq T_j$ and $-\frac12\in W(B_1B_2)$, then the vertices of $T_j$ are eigenvalues of $B_j$. Conversely,
there are such
matrices of order three. For the weights with $\sum_ip_ic_i=\frac12$ on the vertices $c_i$ of $T_j$ we have
$\sum_ip_i|c_i-\frac12|^2=\sum_ip_i|c_i-1|^2-|\frac12-1|^2=\frac34$. So $z=-\frac12$ satisfies \eqref{eq:criterion}
with equality, since
$|-\frac12-\frac12\cdot\frac12|=\frac34$.
\end{remark}

For three factors that are not normal, order two does not suffice either. Let $E_{ij}$ be the matrix of order three
with the entry $1$
at the place $(i,j)$ and zeros elsewhere.

\begin{proposition}\label{prop:three}
Let $A_1=2E_{12}$, $A_2=2E_{23}$ and $A_3=2E_{31}$. Then $W(A_1)=W(A_2)=W(A_3)$ is the closed unit disc, and $8\in
W(A_1A_2A_3)$. If
$B_1,B_2,B_3$ are matrices of order two whose numerical ranges are parts of the closed unit disc, then $8\notin
W(B_1B_2B_3)$.
\end{proposition}

\begin{proof}
We have $A_1A_2A_3=8E_{11}$, and it is well known that $W(2E_{ij})$ is the closed unit disc for $i\ne j$. Let $B$ be a
matrix whose
numerical range is a part of this disc, $y$ a unit vector and $m=y^*By$. By \cite[Propositions 7 and 11]{D2} we have
$|By-my|\le1+\sqrt{1-|m|^2}$. Hence
\[
  |By|^2\le|m|^2+\bigl(1+\sqrt{1-|m|^2}\,\bigr)^2=2+2\sqrt{1-|m|^2}\le4,
\]
and if $|By|=2$, then $m=0$, so $By$ is orthogonal to $y$. In particular, $\norm B\le2$. Now let $x\in\CC^2$ be a unit
vector with
$x^*B_1B_2B_3x=8$. The vectors $B_3x$, $B_2B_3x$ and $B_1^*x$ have at most the lengths $2$, $4$ and $2$, and since
$(B_1^*x)^*(B_2B_3x)=8$, they have exactly these lengths. So $B_3x$ is orthogonal to $x$, and $B_2B_3x$ is orthogonal
to $B_3x$. In
$\CC^2$ this means that $B_2B_3x$ is a multiple of $x$. But $B_1^*x$ is orthogonal to $x$. So $(B_1^*x)^*(B_2B_3x)=0$,
a contradiction.
\end{proof}

\section{Operators}\label{sec:operators}

For a bounded operator $A$ on a complex Hilbert space let $W(A)=\{\langle Ax,x\rangle:|x|=1\}$, and denote the spectrum
of $A$ by
$\sigma(A)$. If $A$ is normal, the closure of $W(A)$ is the convex hull of $\sigma(A)$: the points of $W(A)$ are means of
probability measures on $\sigma(A)$, and all points of $\sigma(A)$ are approximate eigenvalues.

\begin{proposition}\label{prop:operators}
Let $A_1,\dots,A_k$ be bounded normal operators on a complex Hilbert space, $k\ge2$, and let $z\in W(A_1A_2\cdots
A_k)$. Then there are
normal matrices $B_1,\dots,B_k$ of order $3$ with $z\in W(B_1B_2\cdots B_k)$ such that $W(B_j)$ is a part of the
closure of $W(A_j)$ for
all $j$. If $k=2$, the eigenvalues of $B_j$ can be chosen in $\sigma(A_j)$.
\end{proposition}

\begin{proof}
Only the use of Lemma~\ref{lem:three} in the proof of Lemma~\ref{lem:factor}(a) has to be replaced. Let $y$ be a unit
vector and $\mu$
the spectral measure of $A$ for $y$. This is a probability measure on the compact set $\sigma(A)$ with mean $m=\langle
Ay,y\rangle$ and
$\int|w|^2d\mu=|Ay|^2$. Let $K$ be the convex hull of the compact set $\Gamma=\{(w,|w|^2):w\in\sigma(A)\}$ in
$\CC\times\RR=\RR^3$. The
point $(m,|Ay|^2)$ belongs to $K$. Let $h$ be the largest number with $(m,h)\in K$. Then $(m,h)$ is a boundary point of
$K$. So there is a
plane $F$ through it that has $K$ on one side, and $(m,h)$ belongs to $K\cap F$, which is the convex hull of
$\Gamma\cap F$. By the theorem
of Carath\'eodory in the plane $F$, it is a convex combination of at most three points $(c_i,|c_i|^2)$ of $\Gamma$. The
weights $p_i$ of
this combination satisfy $\sum_ip_ic_i=m$ and $\sum_ip_i|c_i|^2=h\ge|Ay|^2$. The rest of the proof remains as it is.
\end{proof}

The closure cannot be left out. Let $U$ be the bilateral shift on $\ell^2(\mathbb Z)$. This is a unitary operator
without eigenvalues, whose
spectrum is the unit circle, and $W(U)=W(U^*)$ is the open unit disc. We have $UU^*=I$ and $1\in W(UU^*)$. But a normal
matrix $B$ with
$W(B)$ in the open unit disc has norm less than $1$. So $1\notin W(B_1B_2)$ for any two such matrices.

\section{Programs and an open question}\label{sec:programs}

Two programs accompany this paper. They are written in Python, need no other packages, and run for less than a minute
each. The program
\file{verify.py} makes $350$ pairs of normal matrices of order $1$ to $7$ and unit vectors $x$ with rational entries,
among them matrices
with eigenvalues on a line or on a circle and with multiple eigenvalues. It finds the three eigenvalues of
Lemma~\ref{lem:three} by
looking at all triples, tests the inequalities of the proof and Remark~\ref{rem:circle} without rounding, and computes
$B_1$
and $B_2$. The program \file{second\_check.py} shares no code with the first one. It finds the three eigenvalues by
moving weights and tests
from outside that $z$ belongs to $W(B_1B_2)$. It also carries out the construction in the proof of
Theorem~\ref{thm:main} for products of up
to seven matrices, some of them normal and some not. Both programs look for normal matrices $B_1,B_2$ of order two with
$W(B_j)\subseteq T$ that come close to the example. The smallest distance from $-\frac12$ to $W(B_1B_2)$ that they find
is about $0.045$. No
computation is used in the proofs.

For more than two normal factors we can also ask for matrices $B_j$ whose eigenvalues are eigenvalues of $A_j$. Then
the proof of
Theorem~\ref{thm:main} works with order four, because there are four eigenvalues and weights with the same mean and
exactly the same
variance. We do not know whether order three suffices.

\subsection*{Acknowledgments}
The author thanks Stephen Drury for the information that he knew the answer to his question.
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}